\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=15.65cm,textheight=24.75cm,centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={A boundary Laplace comparison for the fourth-order Steklov problem},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\title{A boundary Laplace comparison for the fourth-order Steklov problem}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
     \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
     \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\makeatother
\date{}
\newcommand{\av}[1]{\left\langle#1\right\rangle}
\newcommand{\RR}{\mathcal R}
\newcommand{\dd}{\,\mathrm d}
\begin{document}
\begin{abstract}
For every dimension $n\ge2$ we construct strictly convex Euclidean domains arbitrarily close to a ball that violate the proposed lower bound $(n+2)c\lambda/(n-1)$ for the first positive Neumann biharmonic Steklov eigenvalue, as well as nonballs attaining equality with the actual minimum boundary curvature $c$. The optimal universal numerator lies between $n$ and $n+\min\{1/(16n),0.003886245532\}$, with a strict upper inequality. We also determine the first-order minimum of the normalized ratio at fixed small mean support-function deficit.
\end{abstract}
\maketitle
\section{Introduction}
Fourth-order boundary eigenvalue problems arise naturally from variational energies involving second derivatives. Whereas the ordinary Steklov spectrum describes the harmonic response to boundary values, the Neumann biharmonic Steklov problem considered here measures an interior bi-Laplace energy relative to boundary mass under homogeneous normal derivative. The boundary Laplace spectrum provides an intrinsic spectral quantity of a different order. Comparing these quantities under Ricci and principal-curvature assumptions is a basic problem in spectral geometry, where Reilly's integral identity \cite{Reilly} relates the interior Hessian and Ricci terms to boundary geometry.

The ball provides an explicit test model for sharp curvature-dependent constants. Wang and Xia \cite{WX} obtained lower bounds for several bi-Laplace eigenvalue problems and asked whether the ball value of the curvature-dependent comparison in their conjecture is universally valid. The recent work of Lv, Xiong and Zou \cite{LXZ} places this problem in a broader program of spectral comparison on space forms and warped products. We examine how the proposed comparison behaves under deformation of strictly convex Euclidean domains, using the actual minimum curvature rather than an independently chosen lower bound. Our results disprove the proposed numerator in all dimensions already near a ball, identify nonball equality, and sharply constrain the possible universal coefficient with a family of thin convex domains.

Let $M^n$ be a smooth connected compact Riemannian manifold with nonempty smooth boundary $\Sigma$, nonnegative Ricci curvature and all outward principal curvatures at least $c>0$ (sphere convention). Let $\lambda$ be the first positive eigenvalue of $-\Delta_\Sigma$. Throughout, $\Delta=\operatorname{div}\nabla$ denotes the nonpositive Laplacian. Let $\xi_j$ be the positive eigenvalues, in increasing order with multiplicity, of
\[
 \Delta^2u=0,\qquad \partial_\nu u=0,\qquad \partial_\nu\Delta u+\xi u=0;
 \quad \xi=\xi_1 .
\]
Wang and Xia \cite[conjecture (3.52)]{WX} asked whether $\RR=(n-1)\xi/((n+2)c\lambda)\ge1$ with equality only for a ball; see also \cite[Conjecture 21]{LXZ}. Throughout, \(c>0\) is the attained minimum outward principal curvature. We analyze prolate ellipsoids and thin Euclidean convex domains through their boundary geometry and flux spectra.
\begin{theorem}\label{thm:main}
Each prolate ellipsoid with semiaxes $(a,1,\ldots,1)$ and $0<1-a^{-2}\le1/64$ satisfies $\RR<1$. There are strictly convex nonballs arbitrarily close to a ball with $\RR=1$. If $C_n$ is the infimum of $(n-1)\xi/(c\lambda)$ over the above class, and $C_n^{\mathrm{E}}$ over its strictly convex Euclidean domains, then
\[
 n\le C_n\le C_n^{\mathrm{E}}< n+\min\{1/(16n),0.003886245532\}.
\]
\end{theorem}
The classical lower bound of Wang and Xia follows from Reilly's formula \cite{Reilly}: the boundary is connected (otherwise sum the parallel normal variations along a shortest orthogonal geodesic between components: nonnegative Ricci and positive second fundamental forms make the summed index form negative). For homogeneous Neumann data,
\[
 \int_M ((\Delta u)^2-|\nabla^2u|^2-\mathrm{Ric}(\nabla u,\nabla u))
 =\int_\Sigma \mathrm{II}(\nabla_\Sigma u,\nabla_\Sigma u).
\]
Use $|\nabla^2u|^2\ge(\Delta u)^2/n$, boundary Poincar\'e, and $\int(\Delta u)^2=\xi\int_\Sigma u^2$ on the first positive mode to obtain $n\le C_n$. The precise values of the two infima remain an open problem; the following sections give their quantitative upper bounds and a local stability result. Section~\ref{sec:flux} establishes flux duality and the explicit near-ball counterexamples. Section~\ref{sec:variation} studies the first variations, nonball equality, and width stability at fixed mean support deficit. Section~\ref{sec:thin} proves convergence of the full fixed-index ordinary and fourth-order spectra on thin convex domains, and Section~\ref{sec:spindle} evaluates and encloses the comparison on smooth spindles.

\section{Flux duality and prolate ellipsoids}\label{sec:flux}
\begin{lemma}[Flux duality]\label{lem:flux} Let \(\mathcal N\) send a mean-zero boundary Neumann datum to its harmonic extension with zero bulk mean. Then the eigenvalues of \(\mathcal N^*\mathcal N\) are precisely the reciprocals \(1/\xi_j\) of the positive fourth-order Steklov eigenvalues, with multiplicity. \end{lemma}
\begin{proof}
On mean-zero $L^2(\Sigma)$ define $\mathcal Nb=v$ by $\Delta v=0$, $\partial_\nu v=b$, $\int_M v=0$. The weak equation, trace inequality and Poincar\'e bound $\mathcal N$ into $H^1(M)$, so it is compact into $L^2_0(M)$. For $f\in L^2_0(M)$ solve $\Delta u=f$, $\partial_\nu u=0$, normalizing $\int_\Sigma u=0$. Green's formula gives $\int f\mathcal Nb=-\int_\Sigma ub$, hence $\mathcal N^*f=-u|_\Sigma$. The equation $\mathcal N^*\mathcal Nb=b/\xi$ says exactly $\partial_\nu\Delta u=b=-\xi u$ for $f=\mathcal Nb$; both operations reverse and elliptic regularity gives smooth eigenfunctions. Thus $1/\xi_j$ are the positive eigenvalues of $\mathcal N^*\mathcal N$. In particular $\xi\le\int_\Sigma(\nu\cdot e)^2/\int_M((x-\bar x_M)\cdot e)^2$ on a Euclidean domain, by testing the harmonic coordinate. The ordinary Steklov problem instead uses boundary trace of $\mathcal N$, modulo constants.

\end{proof}

\begin{proposition}[Explicit prolate ellipsoids]\label{prop:ellipsoid} For an ellipsoid with semiaxes $(a,1,\ldots,1)$, $0<q=1-a^{-2}\le1/64$, its actual minimum principal curvature is $c=a^{-2}$ and $\RR<1$. \end{proposition}
\begin{proof}
Write $d=n-1$, $q=1-a^{-2}$, $\Psi=1-qx^2$ and parametrize the ellipsoid by $(ax,\sqrt{1-x^2}\,\omega)$. Relative to spherical area the factor is $a\sqrt \Psi$ and the long-axis normal component is $x/(a\sqrt \Psi)$. The tangent second fundamental form is the restriction of $\operatorname{diag}(a^{-2},1,\ldots,1)/\sqrt \Psi$, hence $c=a^{-2}$ by the equatorial long-axis direction. The axial volume moment is $a^3|B^n|/(n+2)$. Taking spherical probability averages gives
\[
 a^4\xi/(n+2)\le \av{x^2/\sqrt \Psi}/\av{x^2}<1+7q/[4(n+2)].
\]
Indeed $\av{x^4}/\av{x^2}=3/(n+2)$ and $(1-u)^{-1/2}$ has derivative less than $7/12$ for $0\le u\le1/64$.

We prove the reverse inequality for $a^2\lambda/d$. For $n=2$ the perimeter is $2\pi a\av{\sqrt \Psi}$, hence $a^2\lambda\ge(1-q/2)^{-1}>1+7q/16$. For $n\ge3$, separate spherical harmonics of degree $j$ in $\omega$. The axial weight is $w=(1-x^2)^{(n-3)/2}\sqrt \Psi$ and the operator multiplied by $a^2$ is
\[
 L_jf=-\frac{1-x^2}{\Psi}f''+
 \left(\frac{dx}{\Psi}-\frac{qx(1-x^2)}{\Psi^2}\right)f'
 +\frac{a^2j(j+n-3)}{1-x^2}f .
\]
In the odd $j=0$ sector test by the positive $\psi=x/\sqrt{1+bx^2}$ on $(0,1)$ with $b=nq/(n+2)$. Setting $u=x^2$ gives
\[
 L_0\psi/\psi=
 \frac{d+(1-u)(3b/(1+bu)-q/\Psi)}{\Psi(1+bu)} .
\]
Indeed \(\Psi(1+bu)=1-(q-b)u-qbu^2\le1-(q-b)u\), so its positive reciprocal is at least \(1+(q-b)u\). Since \(0<b<q\le1/64\), 
\[
 \frac{3b}{1+bu}-\frac{q}{1-qu}\ge3b-3q^2-q-2q^2
 =\frac{2dq}{n+2}-5q^2\ge\frac{7dq}{4(n+2)}.
\]
The last inequality uses \(5q\le5/64<1/10\le d/[4(n+2)]\). Multiplying the lower bound for the numerator by the reciprocal estimate and dropping a nonnegative cross term gives
\[
 L_0\psi/\psi\ge d+\frac{7dq(1-u)}{4(n+2)}+
                    \frac{2dqu}{n+2}
 \ge d\left(1+\frac{7q}{4(n+2)}\right).
\] For $j\ge1$ use $\psi=\sqrt{1-x^2}$ on $(-1,1)$; substitution gives $L_j\psi/\psi\ge(1+(d-1)a^2)/\Psi+qx^2/\Psi^2\ge d+(d-1)q$, sufficient. In both cases the ground-state identity for $p=w(1-x^2)/\Psi$ reads $\int wfL_jf=\int p\psi^2|(f/\psi)'|^2+\int wf^2 L_j\psi/\psi$. Endpoint terms vanish by oddness at zero, smoothness for radial functions at poles, and the order \((1-x^2)^{j/2}\) of a smooth transverse \(j\)-mode there: the boundary term \(p f^2\psi'/\psi\) is \(O((1-x^2)^{(n-3)/2+j})\) for \(j\ge1\). In the odd \(j=0\) case it vanishes at the equator since \(f=O(x)\), \(\psi\asymp x\), and at the pole since \(p=O((1-x^2)^{(n-1)/2})\) and \(\psi'/\psi\) is bounded. Finally in the radial even sector the energy and mass relative to round weights have factors $1/\sqrt \Psi\ge1$, $\sqrt \Psi\le1$. Apply min--max on the full even subspace including constants: its first positive scaled eigenvalue is at least the round degree-two value $2n$. This exhausts all modes. Multiplying the bound by $a^{-4}$ proves the strict comparison in Theorem~\ref{thm:main}. A fixed strict example persists when the interior Euclidean metric is replaced in normal coordinates by a sufficiently small positive constant-curvature perturbation: the forms defining the eigenvalues and the principal curvatures vary continuously.

\end{proof}
\section{The first variation, nonball equality and width}\label{sec:variation}
\begin{theorem}[First-order minimum and width stability]\label{thm:width}
There are strictly convex nonballs arbitrarily close to the unit ball with \(\RR=1\) and actual minimum principal curvature \(c\). For a smooth strictly convex body \(K\) normalized by \(c=1\), let \(p_K\) be its support function and \(\mu=1-\av{p_K}\). Then as \(\mu\downarrow0\),
\[
 \inf_{c=1,\,1-\av{p_K}=\mu}\RR(K)
 =1-\frac{2n}{n^2-1}\mu+O_n(\mu^2).
\]
The convex summand \(K_0\) determined by \(K+K_0=B^n\) has minimum width \(b_{\min}\), and the first-order correction to the minimum obeys a lower bound \(c_n\mu(b_{\min}/\mu)^n-O_n(\mu^2)\). The exponent \(n\) in this width correction is sharp.
\end{theorem}
\begin{proof}
Consider a radial graph $1+f$ over the unit sphere with $\delta=\|f\|_{W^{1,\infty}}$ small. Write $F=\av f$, $m_+=\max_{|e|=1}\av{f(\theta)(e\cdot\theta)^2}$. The first-order splittings of its lowest positive clusters are
\begin{align*}
 \xi/(n+2)&=1+2nF-n(2n+3)m_++O_n(\delta^2),\\
 \lambda/d&=1+n(n-3)F/d-n(n-2)(n+1)m_+/d+O_n(\delta^2).
\end{align*}
To justify the error under \(W^{1,\infty}\) control, use Lemma~\ref{lem:flux}: \(\mathcal N^*\mathcal N\) is built from second-order variational problems, so the radial pullback coefficients and all volume and boundary Jacobians require only \(f,\nabla_S f\). Pull back the Neumann equation by a radial deformation cut off to the identity near zero. Conserve boundary flux as a measure, so the right functional is fixed and the input norm weighted by inverse boundary Jacobian. The elliptic coefficient is $|\det DT|DT^{-1}DT^{-\top}$, output measured with volume Jacobian and with the corresponding mean removed. All have first expansions with $O(\delta^2)$ uniform errors. Inversion on $H^1/\mathbb R$ preserves these expansions by the resolvent identity and uniform coercivity. Boundary Laplace energy and mass are treated on $H^1(\Sigma)/\mathbb R$ in the same manner. Conjugate to a fixed mass or energy inner product. The isolated original cluster is scalar on its eigenspace. In the fixed energy or mass Hilbert space, take the orthogonal splitting into that eigenspace and its complement. For spectral parameters within \(O(\delta)\) of the cluster, the complementary block has uniformly bounded inverse by the unperturbed gap and a Neumann-series estimate. The perturbed off-diagonal blocks are \(O(\delta)\) by the above coefficient bounds, so their Schur correction is \(O(\delta^2)\). The min--max principle, or the block inertia identity at the complementary gap, then bounds the ordered cluster roots by the restricted first-order matrix roots plus \(O(\delta^2)\). Therefore the first variations are the eigenvalues of the restricted difference of forms; an $O(\delta)$ change of frame does not affect their first-order term since the original Rayleigh quotient is stationary there.

On the ball harmonic homogeneous degree $l$ gives flux quotient $l^2(2l+n)$ by polar integration, so the first positive space consists precisely of linear functions. Take the moving frame $e\cdot(x-\bar x_M)$; its flux times Jacobian differs in $L^2$ by $O(\delta)$ from the round flux. For $x=e\cdot\theta$ the area factor is $1+df+O(\delta^2)$ and the normal is $\theta-\nabla_S f+O(\delta^2)$. Integration of $\operatorname{div}_S(x\nabla_Sx)=1-nx^2$ gives the relative flux-square variation $n\av{f(2-(n+1)x^2)}$; the relative volume variance changes by $n(n+2)\av{fx^2}$. Their difference is minimized along a direction giving $m_+$. For the boundary Laplacian use $x$ pulled back and mean corrected. The metric changes by $2f$ times the round metric to first order; the energy varies relatively by $n(n-3)\av{f(1-x^2)}/d$ and the mass by $nd\av{fx^2}$. This gives the second expansion, with zero moment coefficient for $n=2$. Division yields
\[
 d\xi/((n+2)\lambda)=1+\tfrac n d[(n+1)F-(n^2+2n-1)m_+]+O_n(\delta^2).
\]
\emph{Nonball equality.} For fixed smooth support perturbation $1+tg$, the radial perturbation is $tg+O_g(t^2)$ in $C^1$, by the normal parametrization $(1+tg)\theta+t\nabla_Sg$. The principal radii are the eigenvalues of $I+t(\nabla_S^2 g+gI)$; put $\rho(g)=\max\lambda_{\max}(\nabla_S^2g+gI)$. Thus $c^{-1}=1+t\rho(g)$. For $g=x^2$, $\rho=2$, and the moment $\av{x^4}=3/[n(n+2)]$ gives right derivative $-1/(n+2)$ for $\RR$. For $Y=\operatorname{Re}(\theta_1+i\theta_2)^4$ both the mean and the second moments vanish, while $\rho(Y)>0$ since $\Delta_SY+dY$ changes sign. The path $(1-s)x^2+sY$ of support perturbations gives strictly convex bodies for uniform small $t>0$ and is continuous in both spectra and $c$. The endpoint ratios straddle one. Every intermediate support contains a nonzero higher harmonic and is not that of a translated ball. This proves the claimed nonball equality.
\emph{Width stability.} Normalize a smooth strictly convex body by $c=1$, let $p_K$ be its support, $g=1-p_K$ and $\mu=\av g$. The radius tensor gives $\nabla_S^2g+gI\ge0$; the one-homogeneous extension $G$ is convex (first on lines avoiding zero by its Hessian, then on all lines by continuity). Thus $g$ supports a convex summand $K_0$ of the unit ball: $K+K_0=B$. Translate oppositely so $0\in K_0$. For $y\in K_0$, $g(\theta)\ge(\theta\cdot y)_+$ yields $|y|\le C(n)\mu$, so $\|g\|_{W^{1,\infty}}\le C(n)\mu$. The normal parametrization $(1-g)\theta-\nabla_Sg$ differs in direction from $\theta$ by $O_n(\mu)$ and in radius from $1-g$ at that direction by $O_n(\mu^2)$. The radial graph has gradient $O_n(\mu)$ by its normal. Substitution in the preceding quotient gives, for $D_e=\av{g((n+1)(\theta\cdot e)^2-1)}$,
\[
 \RR=1-\frac{2n}{n^2-1}\mu+\frac{n(n^2+2n-1)}{n^2-1}\min_e D_e+O_n(\mu^2).
\]
For standard Gaussian $X$ with density $\phi_n$, integration by parts and $\mathbb E|X|^3=(n+1)\mathbb E|X|$ give $(\mathbb E|X|)D_e=\int\phi_n\dd(\partial_{ee}G)\ge0$. This follows for nonsmooth supports by integrating the linewise second derivative measures; linear growth kills the Gaussian boundary terms. Write $b_e$ for the width of $K_0$ in direction $e$. On the line $z+\mathbb R e$, $z\perp e$, $|z|\le b_e/(4C(n)\mu)$, a support point at $z+e$ lies within $C(n)\mu|z|$ in its $e$ coordinate of the upper endpoint, by comparison with any support point in direction $e$; similarly at $z-e$. Thus the slope variation on $[-1,1]$ is at least $b_e/2$. On every full line the variation is at most $b_e$. Integrate against the Gaussian to get
\[
 c_n b_e^n/\mu^{n-1}\le D_e\le C(n)b_e.
\]
\emph{Sharpness.} For sharpness approximate the equatorial disk normal to $e$ by an oblate ellipsoid of axial radius $\tau$, support $g_\tau=\sqrt{1-(1-\tau^2)(\theta\cdot e)^2}$. It differs uniformly from the disk support by at most $\tau$; its radii are $1/g_\tau$ when present and $\tau^2/g_\tau^3$. Replace it by $\tilde g=\mu(g_\tau-\tau^2)/\av{g_\tau-\tau^2}$ and take $\tau=C'_n\mu$ with large $C'_n$. The radius tensor lies between zero and $I/2$ and has a zero eigenvalue somewhere; $1-\tilde g$ therefore gives a smooth body with actual minimum curvature one. The disk has $D_e=0$ since its homogeneous extension is constant along $e$, so the constructed $D_e=O_n(\mu^2)$. We obtain
\[
 \inf_{c=1,\,1-\av{p_K}=\mu}\RR(K)=1-2n\mu/(n^2-1)+O_n(\mu^2).
\]

The correction to the linear minimum is at least $c_n\mu(b_{\min}/\mu)^n-O_n(\mu^2)$; it is $o(\mu)$ exactly when $b_{\min}/\mu\to0$. The exponent is sharp for the first-order term: the convex hull of the unit equatorial disk and $\pm te$ has minimum width comparable to $t$ and differs from the disk in support by at most $t$ on two caps of angular radius $O(t)$. Hence $D_e=O_n(t^n)$. Smooth by positive rotational convolution with uniform error $o(t^n)$ and sufficiently small kernel that a smaller polar cap is still linear. The smooth support has zero radius somewhere; scale its mean to $\mu=o(t^n)$ sufficiently small to keep its radius norm below one. Subtracting the resulting smooth support from \(1\) gives admissible \(K\), proving the width exponent \(n\) is sharp in the first-order correction.

\emph{Ordinary Steklov comparison.} For the ordinary first Steklov value, the moving linear harmonic frame has relative energy variation $n\av f$ and relative boundary mass variation $n(n+1)\av{fx^2}$. This gives $\sigma_1=1+n\min_eD_e+O_n(\mu^2)$ and identifies the same width correction in the two ratios.

\end{proof}
\section{Limits on thin domains}\label{sec:thin}
Let $\Omega_\varepsilon=\{(s,Y):|s|<1, |Y|<\varepsilon f_\varepsilon(s)\}$ be smooth and convex, with positive even concave $f_\varepsilon$ vanishing at the ends and converging uniformly to $h=1-s^2$. Set $w=h^{d-1}$. On $L^2(w\dd s)$ define $L=-w^{-1}(h^d\partial_s)'$ by its natural energy form $\int wh|v'|^2$. Let $\ell_j$ be its positive eigenvalues and $\Lambda_j$ the min--max values on $\operatorname{Dom} L$ modulo constants of
\[
 \int w|Lv|^2\big/\inf_b\int wh|v-b|^2.
\]
\begin{theorem}[Spectral limits on thin convex domains]\label{thm:thin} For each fixed positive index, counted with multiplicities,
\[
 d\sigma_j(\Omega_\varepsilon)/\varepsilon\to\ell_j,\qquad
 d\xi_j(\Omega_\varepsilon)/\varepsilon\to\Lambda_j.
\]
\end{theorem}
\begin{proof}

In coordinates $Y=\varepsilon y$ write $K_\varepsilon$ for the rescaled domain. Normalize bulk measure by $\dd V=\dd s\dd y/|B^d|$ and boundary measure by $\dd S=f_\varepsilon^{d-1}\sqrt{1+\varepsilon^2 f_\varepsilon'^2}\dd s\dd\omega$, with angular probability measure (also for $S^0$). The physical factors are $\varepsilon^d |B^d|$ and $d\varepsilon^{d-1}|B^d|$. The resulting axial densities tend weakly to $wh,w$: $\sqrt{1+\varepsilon^2 f'^2}-1\le\varepsilon |f'|$ and concavity bounds its weighted integral. This also gives weak convergence of continuous boundary tests at $(s,f_\varepsilon(s)\omega)$.

Uniform concentric inner and outer ball bounds on $K_\varepsilon$ control its convex gauge and inverse, hence its radial maps from the unit ball are uniformly bi-Lipschitz and converge uniformly to the limit radial map. Bulk Poincar\'e and the trace bound are uniform: the actual rescaled surface area dominates $d|B^d|\dd S$. Suppose $v_\varepsilon$ has zero bulk mean and
\[
 E_\varepsilon(v_\varepsilon)=\int (|\partial_s v_\varepsilon|^2+\varepsilon^{-2}|\nabla_yv_\varepsilon|^2)\dd V\le C.
\]
On interior compact subdomains the weak $H^1$ limit is $v(s)$ by vanishing transverse gradients and connected fibers. On the ball, Rellich and compactness of the trace give strong convergence in the two fixed $L^2$ spaces. Their identified limits are $v$ and its trace composed with the limit radial map: on interior compacts use local strong convergence, density of continuous functions and the uniform Jacobian bounds; weak $H^1$ convergence then identifies the trace, which away from the tips equals the trace of the locally one-dimensional $H^1$ function. The pullback measure densities are uniformly bounded, so approximation by continuous functions and weak measure convergence preserve all quadratic masses and mixed inner products. The limiting bulk mean is zero and interior exhaustion bounds $\int wh|v'|^2$ by the lower limit of the energies.

The scaled ordinary Steklov quotient is $E_\varepsilon$ divided by boundary trace variance. Axial polynomial subspaces supply the upper bound; the first $j$ boundary-orthonormal modes, shifted to zero bulk mean, give the lower bound by the just-proved compactness for all linear combinations. Polynomials are dense in the energy norm: truncate values, make the resulting bounded function constant beyond inner endpoint cuts, then smooth on the remaining interval and approximate its derivative uniformly. The limiting eigenbasis is the Jacobi basis described below. For the fourth-order problem take physical Neumann input $\varepsilon b_\varepsilon$ with zero boundary mean. Its harmonic image satisfies
\[
 \int(\partial_s v_\varepsilon\partial_s\eta+\varepsilon^{-2}\nabla_yv_\varepsilon\cdot\nabla_y\eta)\dd V
   =d\int b_\varepsilon\eta\dd S .
\]
Bounded boundary input in $L^2$ gives bounded energy by the uniform trace bound. Its pushforward under $s$ converges on a subsequence to $wb\dd s$ with $\int wb=0$ and $\int wb^2\le\liminf\int b_\varepsilon^2\dd S$, by Cauchy--Schwarz and density of continuous tests. Testing with smooth axial $\eta$ and exhausting from the interior (the leftover term is bounded by a constant times the square root of the tail volume) gives $Lv=db$, with $\int whv=0$. Trace convergence gives \(v\in L^2(w)\) and the preceding lower semicontinuity gives \(\int wh|v'|^2<\infty\). The form domain is the space of such locally \(H^1\) functions, with the natural energy norm. Since polynomials are dense in that norm as proved above, the weak identity \(\int wh v'\eta'=d\int wb\eta\) extends to all form-domain test functions, and \(b\in L^2(w)\). The self-adjoint operator associated with the closed natural form therefore has \(v\in\operatorname{Dom}L\) and \(Lv=db\). Its kernel consists of constants, and the bulk mean fixes \(v\) uniquely. The scaled quotient is $d^2\int b_\varepsilon^2\dd S/\int v_\varepsilon^2\dd V$. For a finite Jacobi expansion use $b=Lv/d$ on the moving boundary, subtract its boundary mean, and take the limit of both masses as above. Finite expansions are dense in the graph norm. Conversely normalize the low harmonic outputs to be bulk orthonormal; their inputs are bounded by the upper bound, their output masses converge strongly, and their input masses are lower semicontinuous for all combinations. Applying min--max to these subspaces proves the two spectral convergence statements.
\end{proof}
\section{Smooth spindles and the coefficient of the comparison}\label{sec:spindle}
\begin{proposition}[Bounds for the smooth spindle family]\label{prop:spindle}
For the spindles defined below, the comparison coefficient has limit \(D_n\) as \(\varepsilon\downarrow0\), and
\[
 n\le D_n<n+\min\{1/(16n),\,0.003886245532\},\qquad
 D_n=n+\frac{1}{16n}+O(n^{-2}) .
\]
The maximum of \(D_n-n\) over \(n\ge2\) occurs uniquely at \(n=5\).
\end{proposition}
\begin{proof}
Take $f=\sqrt{h(h+\delta)}$, $\delta=\varepsilon^4$, $0<\varepsilon<1/4$. The squared-radius equation has nonzero $s$ derivative at each pole, so its tips are smooth. Here $f'=-s(2h+\delta)/f$ and $-f''=(2h+\delta)/f+s^2\delta^2/f^3$. Write $Q=f^2+\varepsilon^2s^2(2h+\delta)^2$. The meridional curvature is $\varepsilon[(2h+\delta)f^2+s^2\delta^2]/Q^{3/2}$ and the other curvatures, when present, are $1/(\varepsilon\sqrt Q)$. Strict convexity follows. Since $Q=(1+4\varepsilon^2s^2)f^2+\varepsilon^2s^2\delta^2$, convexity of $x^{3/2}$ gives
\[
 Q^{3/2}\le\sqrt{1+\varepsilon^2}\big[(1+4\varepsilon^2)^{3/2} f^3+\varepsilon^2|s|^3\delta^3\big].
\]
The meridional numerator divided by $\varepsilon$ is at least $2 f^3+s^2\delta^2$, so the minimum is asymptotically bounded below by $2\varepsilon$; the equator supplies the matching upper estimate. Thus $c/(2\varepsilon)\to1$.

Let $x$ now be signed meridional arclength from the equator, $-a_\varepsilon\le x\le a_\varepsilon$. Concavity gives $|x-s|\le\varepsilon f(0)$, hence $a_\varepsilon\to1$. For $n=2$, perimeter $4a_\varepsilon$ gives $\lambda\to\pi^2/4$. For $n>2$ the nonaxial boundary modes are bounded below by $(n-2)/(\varepsilon f(0))^2$ by angular Poincar\'e. The axial quotient in $z=x/a_\varepsilon$ is $a_\varepsilon^{-2}$ times the derivative energy quotient weighted in both numerator and denominator by $w_\varepsilon=f(s(z))^{d-1}$. These weights converge uniformly to $w$ and are decreasing toward each tip. Fixed smooth test functions give the limiting upper bound. If derivatives have energy at most $E$, the center value of a mass-normalized function is bounded by the interior $H^1$ estimate, and for $z>0$
\[
 w_\varepsilon(z)|v(z)-v(0)|^2\le E\int_0^z w_\varepsilon(z)/w_\varepsilon(y)\dd y\le E.
\]
Tip intervals of length $\rho$ thus carry at most $O(\rho)$ mass, likewise at the other end. Interior compactness and lower semicontinuity give the reverse bound, preserving both mass and mean. Write $\lambda_*$ for the first positive eigenvalue of this weighted derivative quotient, including the $d=1$ case. The limiting ratio is
\[
 D_n=\lim (n-1)\xi/(c\lambda)=\Lambda_1/(2\lambda_*).
\]

To estimate \(D_n=\Lambda_1/(2\lambda_*)\), represent the inverse operators in an orthonormal Jacobi basis and bound the infinite tails by Schur complements. Let $\psi_j^d$ be the orthonormal polynomials with positive leading coefficient in $L^2(h^{d-1}\dd s)$. The polynomial-preserving symmetric $L$ gives eigenvalues $\ell_j=j(j+2d-1)$ by its leading coefficient; completeness follows by polynomial density. Derivative orthogonality gives $(\psi_j^d)'=\sqrt{\ell_j}\psi_{j-1}^{d+1}$. Multiplication by $s$ has consecutive off-diagonal entries $\sqrt{b_j(d)}$, $b_j(d)=(j+1)(j+2d-1)/[(2j+2d-1)(2j+2d+1)]$, $b_{-1}=0$: the monic coefficient of $s^{j-2}$ given by the eigenvalue equation is $-j(j-1)/(2(2j+2d-3))$, and its consecutive differences yield the monic recurrence. Therefore the multiplication matrix $H^d$ of $h$ has $H^d_{jj}=1-b_{j-1}-b_j$, $H^d_{j,j+2}=-\sqrt{b_jb_{j+1}}$, no other nondiagonal entries, and $0\le H^d\le1$.

For $i,j\ge1$ the two positive compact inverse matrices are
\[
 M^{(1)}_{ij}=H^{d+1}_{i-1,j-1}/\sqrt{\ell_i\ell_j},\qquad
 M^{(2)}_{ij}=(H^d_{ij}-H^d_{i0}H^d_{0j}/H^d_{00})/(\ell_i\ell_j).
\]
For the first, the solution of the weighted derivative problem with right side $\psi_j^d$ has derivative $h(\psi_j^d)'/\ell_j$ by the weak Jacobi equation; pairing derivative energies gives $M^{(1)}$. For the second use $Lv$ coefficients in the quotient for $\Lambda_1$; minimization of the $wh$-mass over constants gives the displayed Schur complement. Compactness follows from the diagonal factors tending to zero. Their respective largest eigenvalues are $1/\lambda_*$, $1/\Lambda_1$. The even blocks have norms at most $1/\ell_2$, $1/\ell_2^2$, strictly smaller than the respective first diagonals $n/[(n-1)(2n+1)]$, $1/[(2n-2)(2n+1)]$. Restrict to odd indices.

For a first coordinate with diagonal $a_*$, coupling norm squared $v$ and tail bound $b_*<a_*$, Schur elimination at the largest eigenvalue gives the upper bound $a_*+v/(a_*-b_*)$ (the largest eigenvalue is at least $a_*$). For $M^{(1)}$ use $v=1/[3(n-1)(2n+1)^2(2n+3)]$, $b_*=1/(6n)$; for $M^{(2)}$ use $v=1/[12n^2(n-1)(2n+1)^2(2n+3)]$, $b_*=1/(6n)^2$. These come from the displayed entries and the next odd Jacobi eigenvalue. Inverting gives
\[
 \lambda_*\ge\frac{(n-1)(2n+3)(4n^2+n+1)}{n(n+1)(4n+1)},\qquad
 \Lambda_1/2\ge\frac{(n-1)(2n+3)(16n^2+n+1)}{16n^2+17n-3}.
\]
For the reverse bounds test the boundary quotient with $s-s^3/2$, and the fourth-order quotient with $s+\beta s^3$, $\beta=-(n-1)/(8n)$. Set $M_j=\int w s^{2j}/\int w$; integration by parts gives $M_0=1$, $M_{j+1}/M_j=(2j+1)/(2n+2j-1)$. The two bounds for $\lambda_*$ and $\Lambda_1/2$ are respectively
\[
 \frac{1-3M_1+9M_2/4}{M_1-M_2+M_3/4},\qquad
 \frac{\alpha_0^2M_1+2\alpha_0\beta_0M_2+\beta_0^2M_3}
 {2[M_1-M_2+2\beta(M_2-M_3)+\beta^2(M_3-M_4)]},
\]
where \(\alpha_0=2d-6\beta,\ \beta_0=6n\beta\) by applying \(L\). Combining opposite bounds in $D_n$ gives
\begin{align*}
 \frac{16n^3-140n^2+25n+9}{(16n^2-24n+11)(16n^2+17n-3)}
 &\le D_n-n\\
 &\le \frac{2n(n-1)(64n^4+280n^3+33n^2-192n-45)}{T},
\end{align*}
where $T=(2n+3)(4n^2+n+1)(256n^4+928n^3+831n^2+210n+15)$. Subtract the last bound from $1/(16n)$ and clear $16nT$: the result is $4096n^6+28824n^5+25922n^4+5295n^3+2313n^2+705n+45>0$. Both rational bounds have leading correction \(1/(16n)\), proving the asserted asymptotic expansion for the spindle family.

The sharper dimension-independent bound follows from an exact finite-dimensional enclosure by seven-row truncations. Truncate each odd block to its first seven rows, with matrix $A_7$, next coupling squared $v$, first diagonal $a_*$ and tail bound $b_*=1/\ell_{15}$ or $1/\ell_{15}^2$. The top eigenvalue of the infinite block lies between those of $A_7$ and $A_7+v e_7 e_7^\top/(a_*-b_*)$. Each odd block is tridiagonal, so the head--tail coupling has rank one, between the seventh and eighth coordinates. At its top eigenvalue \(t\ge a_*>b_*\), the tail resolvent satisfies \(0<(tI-B_{\mathrm{tail}})^{-1}\preceq(a_*-b_*)^{-1}I\); hence eliminating the tail adds at most the stated rank-one operator to \(A_7\). To bisect their top eigenvalues use positivity of the successive leading minors $p_0(t)=1,\ p_1(t)=t-a_1,\ p_i(t)=(t-a_i)p_{i-1}(t)-v_{i-1}p_{i-2}(t)$ for $tI-A$; all inputs are rational. Starting at the largest diagonal and the upper norm bound furnished by $H\le1$ (plus the last-diagonal correction for the upper matrix), 50 bisections yield the following strict one-unit enclosures, each entry \(m_n\) satisfying \(m_n<10^{12}(D_n-n)<m_n+1\):
\[
\begin{array}{c|rrrrr}\hline
n=2,\ldots,6 &2057760073&3284928562&3756346709&3886245531&3859589093\\
7,\ldots,11&3760572521&3629592720&3486815314&3342514905&3201908558\\
12,\ldots,16&3067541309&2940516883&2821155438&2709354745&2604792393\\\hline
\end{array}
\]
The displayed exact-rational Sturm recurrence is implemented in the accompanying \texttt{jacobi.py}; \texttt{check.py} replays the fifteen strict enclosures using seven rows and fifty bisections. For $n\ge17$, $1/(16n)\le1/272$ is below the five-dimensional lower endpoint. Thus the maximum spindle excess \(D_n-n\) over all \(n\ge2\) occurs uniquely at \(n=5\) and is strictly below \(0.003886245532\). The lower bound \(D_n\ge n\) follows from the Reilly estimate on the smooth approximants, and convergence proves the proposition. Approximating the limits by smooth spindles gives the remaining strict upper bound in Theorem~\ref{thm:main}.
\end{proof}
\section*{Declaration of AI assistance}
OpenAI's ChatGPT was used extensively in the mathematical exploration, development of proofs, computational checks, literature review, and preparation of this manuscript. The authors directed the research and selected the results presented in this work. The authors take full responsibility for the mathematical claims and the final manuscript.

\end{document}